\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]

\newcommand{\bmD}{d_{\rm BM}}
\newcommand{\RR}{\mathbb R}

\newcommand{\papertitle}{The finite-distance stability switch for symmetric decagons}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}\PaperAuthors{Robert Barritz}\PaperPublicVersion{1}\PaperEditionDate{22 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
At a fixed small Banach--Mazur distance excess \(h\) from the affine-regular hexagon, consider symmetric decagons whose centering gap falls within \(e\) of its maximum. The limiting stability profile has a switch at \(e/h^6=\tau_*\). We determine which deformations attain the largest displacement after optimal linear alignment for positive \(h\) near this switch. The switch deficit is \(\tau_*h^6-30.8921157535\ldots\,h^7+O(h^8)\). Decreasing the radius along the four-contact family wins below it. Above it, opening one split contact and reoptimizing the radius gives the largest displacement. At equal deficit the two radial directions themselves separate at seventh order. The full comparison is conditional on the stated vertex-index and localization results.
\end{abstract}
\PaperAssuranceStatus{This theorem is provisional. Its comparison over all decagons uses earlier provisional results about minimizing enclosures and extremal shapes. AI reviews of the proof note and complete preceding manuscript reconstructed the switch and tested the branch alignments. Exact computations check the coefficients and selected finite polygons. Independent verification of the global argument and its premises remains open. Qualified human mathematical examination and formal proof verification are undocumented.}

\section{Which deformation wins at positive distance?}
For a convex body \(K=-K\subset\RR^2\) with interior, an enclosing polygon costs the sum of the gauges \(\|x\|_K=\inf\{t>0:x\in tK\}\) of its extreme vertices. Write \(V(K)\) for the infimum over all enclosing polygons \cite{bl}, \(W(K)\) for the infimum over origin-centered enclosing parallelograms and \(G(K)=W(K)-V(K)\) for the centering gap. We use the untranslated linear distance
\[
 \bmD(K,L)=\inf\{d\ge1:L\subset AK\subset dL,\ A\in{\rm GL}(2,\RR)\}.
\]
Put \(H=\{(x,y):|x|,|y|,|y-x|\le1\}\). Let \(\mathcal D_h\) be the class of origin-symmetric planar convex polygons with exactly ten extreme vertices and \(\bmD(K,H)=1+h\). Under the hypotheses below the level maximum \(M_{10}(h)=\max_{\mathcal D_h}G\) has one maximizing linear-equivalence class \(K_h^*\) for all sufficiently small positive \(h\) \cite[Theorem~1.1]{finite}. Define
\[
 D(K)=M_{10}(h)-G(K),\qquad \rho(K)=\bmD(K,K_h^*)-1,\qquad
 \omega_h(e)=\sup_{K\in\mathcal D_h,\ D(K)\le e}\rho(K).
\]

On the four-contact family the split endpoint stays at a hexagon vertex while the cap, gauge and centered-orientation constraints remain equalities. One can either change the radius along that family or release the contact on the long side adjacent to the split endpoint. Each of these deformations preserves the prescribed hexagon distance. Their distance from the \emph{maximizing decagon} is a second optimization over linear maps.

Write C, S, F and Q for the crossover, fixed-distance stability, finite maximizer and quartic preprints \cite{cross,stability,finite,quartic}, respectively. Put
\[
 q=2^{1/4},\quad r=\sqrt2,\quad v=1+1/r,\quad a=1-1/r,\quad
 \lambda=(12+r)/24,\quad b=v/\lambda .
\]
At \(\tau=e/h^6\), C, Theorem~1.1, gives two limiting values of \(\omega_h(e)/h^4\), namely \(v\sqrt{2\tau/r}\) on the radial branch and \(b\tau+a^2/(2rb)\) on the split branch in its maximizing regime. Where they agree, the limiting comparison leaves both signs of radial displacement and the split deformation tied. Set
\[
 \tau_*=\frac{(v+q^3)^2}{2rb^2}=0.435270253912\ldots,\qquad
 X=\sqrt{2\tau_*/r},\qquad x_m=-\frac{a}{rb}.
\]
\begin{theorem}[Finite switch]\label{th:switch}
Assume the predecessor hypotheses below. There exist \(h_0>0\) and an open interval \(J\) containing \(\tau_*\) such that for \(0<h<h_0\), \(e/h^6\in J\), the stability modulus has a single switch \(e_*(h)=h^6\tau_c(h)\). The function \(\tau_c\) is real analytic at zero, and
\[
 e_*(h)=\tau_*h^6+\kappa h^7+O(h^8),\qquad
 \kappa=-\frac{323817+185596q+223992q^2+249648q^3}{41472}.
\]
When \(e<e_*(h)\), the maximizing deformation decreases the four-contact radius. When \(e>e_*(h)\), it releases the adjacent long-side contact and takes the unique maximizing radius in a neighborhood of \(x_m\). At equality both classes attain. The description is up to the linear equivalences and symmetries of the chart. If \(\rho_\pm\) are the distances in excess of one on the increasing and decreasing radial branches at the same deficit, then uniformly on a possibly smaller \(J\),
\[
 \rho_-(h,\tau)-\rho_+(h,\tau)=(3+2\sqrt2)\tau h^7+O(h^8).
\]
\end{theorem}

\paragraph{How the proof works.}
We extend ten explicit incidence formulas to a box of twelve contact slacks and one radius, where exact geometric meaning is needed only at actual decagons. Strict losses for spending deficit outside the active contacts reduce the maximum to three families. Two alignments require special care: some radial dual weights vanish to order two, and the limiting split alignment leaves a shear free. Once these maps are determined, a comparison at equal deficit gives the coefficient \(\kappa\) and the side of the switch on which each deformation wins.

\paragraph{Predecessor hypotheses.}
The author's provisional preprints supply the hexagon minimum \(3+2\sqrt2\) (H1), the full hexagon equality classification including off-center enclosures (H2), quantitative shape extraction (P1), and localized bounds for every relevant actual enclosure on a common collar (P2). H1 differs from the value \(6\) asserted by Bezdek and Litvak for the affine-regular hexagon \cite[abstract and Remark~2 after Theorem~4.1, arXiv edition]{bl}. Q, \S2, gives the precise imports. F, Theorem~1.1 and Lemma~4.2, supplies the maximizing class and the inverse slack chart. Entry from below uses S, Lemma~5.1, Q, Lemmas~3.1--3.2 and Theorem~5.2, and the map compactness in \cite[\S6]{ce}. C, Lemma~2.1 and \S\S3--5, supplies the scaled entry, realizable contacts, actual-map localization and limiting dual problem. We check the new finite optimizations under these hypotheses.
\section{The compact scaled problem}

In F's analytic inverse chart take the radius coordinate \(t\) and twelve slacks \(c\). If \(t_*(h)\) is the stationary parameter on its zero-slack line, put \(t=t_*(h)+hx,\ c=h^2 y\). The physical radial variable is \(Z=1+r+z_1h+h^2t\), where \(z_1=13/12+5r/6\). Retain F's normalized objective \(f\), including its orientation-loss coordinate. For an actual lift the exact deficit in units of \(h^6\) is
\[
 E_h(x,y)=[f(h,t_*,0)-f(h,t_*+hx,h^2y)]/h^2 .
\]
We order the arguments here as radius and then slacks. This expression extends analytically through \(h=0\), by stationarity and the analytic chart. Its limit with derivatives on compact sets is \(E_0=rx^2/2+\sum\lambda_i y_i\), with all twelve prices strictly positive (F, \S 4; C, \S 2). C, Lemma 2.1, with its cited map compactness and quartic extraction, places every actual competitor with \(D\le\tau h^6\) in a common compact scaled box. For the upper bound allow every point of the box satisfying \(y\ge0,\ E_h\le\tau\); general points of this relaxation need not give the actual gap or exact hexagon distance. C, \S 3, proves exact level, the needed contact and index identities, and admissibility when only \(y_7,y_{11}\) may be nonzero. These results give actual bodies at every candidate maximum retained below.

Work in the image coordinates of C, \S 3. Let \(P_i,P'_i\) denote base and moving vertices, \(P_{i+5}=-P_i\), and \(n_i,n'_i\) their normalized side rows. For \(0\le i\le4\) number the two incident endpoints \(l=i,i+1\) by \(j=2i,2i+1\). On the formal box these symbols denote the explicit chart formulas. The short-side row is regular through \(h=0\) by the equations \(n'_4 E'_1=-1,\ n'_4 V'_s=0\), whose determinant has nonzero limit.

For clarity, the free slacks in C, \S3, are \(c_7\), release of the long side adjacent to the split, and \(c_{11}\), loss of the centered orientation tie. At zero slack the short endpoint is fixed at \(-e_1\). The scaled displacement in the other ten slack directions vanishes to leading order. In the limiting frame the five endpoints are \(e_1,(1,1),e_2,(-(2-r),r-1),-e_1\); the last side terminates at \(-P_0\). Define \(\theta=r-1,\ T=1+r,\ s_0=2-r,\ B_0=T/2,\ c_0=\theta/T\). For the incidence ordering above the columns computed in C, \S4, are
\[
\begin{aligned}
 b_t&=(0,0,0,-(2+3r)/6,0,-c_0/s_0,c_0/\theta,0,0,v),\\
 b_7&=(0,0,0,-r/3,0,0,0,T,0,0),\\
 b_{11}&=(0,0,0,-1/(3B_0),0,0,0,0,0,0).
\end{aligned}
\]
The price of \(c_{11}\) is \((11-5r)/12\).

On an actual lift, C, \S 4 (proof of Proposition 4.1), bounds every optimal relative map, up to scalar and sign, by \(I+h^4 L\) with \({\rm tr}\,L=0,\ |L|\le C_1\). Indeed its error scale \(h^3|t-t_*|+h^2\sum c_i\) is \(O(h^4)\) throughout our scaled box. The unequal break positions on a hexagon side exclude the other symmetries. Every nonincident inequality tight at the limit has a margin of order \(h\), so only the ten incident inequalities enter either norm for bounded \(L\). These statements identify the true metric on actual lifts.

Write \(m=h^4\). For the forward direction put \(F_j=(n_i(I+mL)P'_l-1)/m\), and in reverse put \(R_j=(n'_i(I-mL)P_l-1)/m\), where \(l\) is the corresponding endpoint. Define \(F_L=\max F_j,\ R_L=\max R_j\). In dimension two \({\rm adj}(I+mL)=I-mL\), so the ten incidence rows define the following comparison function, equal to the exact scaled excess for that map on actual lifts:
\[
 H_h(x,y,L)=\frac{F_L+R_L+m(F_LR_L-\det L)}{1+m^2\det L}.\tag{1}
\]
The individual entries are affine in \(L\), and analytically regular in \(h,x,y\). To see regularity of the quotients, C's projected radial derivative is \(O(h^3)\) on its zero-slack line, while adding \(c=h^2y\) gives normal movement \(O(h^4)\). At the sliding edge vertex the leading tangential motion is annihilated; on the short side the regular equations for \(n_4\) cancel its shrinking length. The reversed endpoint identity \(n'_iP'_l=1\) gives the negative leading signal. The analytic numerators vanish through degree three identically for bounded \(x,y\) (equivalently first use positive controls on an open set and extend the identities). Division by \(h^4\) therefore gives convergence with derivatives on smaller boxes. At \(h=0\),
\[
 F_j=z_j+n_i^0LP_l^0,\quad R_j=-F_j,\quad
 z=x\,b_t+y_7 b_7+y_{11} b_{11},
\]
with the three ten-component arrays exactly as in C, \S 4. Write \(\mathcal A_j(L)=n_i^0 LP_l^0\) and \(\operatorname{osc} u=\max_j u_j-\min_j u_j\). On trace-free matrices \(\operatorname{osc}\mathcal A(L)\ge d|L|\) with \(d>0\): if all moments agree, subtract that common scalar times the identity and use the spanning incidence rows of C, \S 4. Compactness of the unit sphere gives the inequality. Set \(B_z=\sup\operatorname{osc}z\) on the chosen control box and choose \(R>C_1\) with \(dR>2B_z+1\). Define
\[
 \mathcal V_h(x,y)=\min_{\operatorname{tr}L=0,\ |L|\le R} H_h(x,y,L).
\]
At \(h=0\) the boundary values exceed the value at \(L=0\) by at least \(dR-2B_z\). Uniform convergence on the fixed ball preserves a positive boundary margin and interior minimizers. The limit is \(N(z)=\inf_L\operatorname{osc}(z+\mathcal A(L))\). The individual pair functions are analytic, while the minimized maximum is locally Lipschitz. At actual lifts \(\mathcal V_h=\rho/h^4\) by the geometric comparison above. Everywhere else it serves only as a function of the formal coordinates. Its maximum over the relaxation bounds the actual supremum from above.

\section{Why the full finite maximum uses only the stated branches}

\paragraph{The crux of the proof.} A competitor may release an arbitrarily small additional contact. To exclude it we need a strict loss \emph{per unit of released slack}, uniformly as the best aligning map changes. The following argument provides this estimate; strict separation of the \emph{values} of three witnesses does not exclude a competitor releasing a tiny additional contact.

The limiting width is the maximum over signed dual circuits \(\pi\) of \(\pi z\). Convex mixtures are also allowed. At nonzero width, positive and negative mass each total one and their matrix moments agree. In the dual ball the remaining extreme possibilities cannot exceed the 57 circuits and their negatives computed in C, \S 5; trace normalization gives the same moments, since every incident row takes value one on the identity. For each signed choice set \(A=\pi b_t,\ S=\pi b_7,\ O=\pi b_{11},\ B=\max(0,S/\lambda,O/\lambda_{11})\). At the tie optimize \(Ax+B(\tau_*-rx^2/2)\) on \([-X,X]\). Enumeration in the exact field \(\mathbb Q(q)\) gives just two radial supports for each sign (\(\{8,9\}\) and \(\{0,7,9\}\)), and one mixed support (\(\{1,2,6,7\}\)). All other signed circuit maxima have a strictly smaller value (smallest gap \((-74+53r)/192\), at the circuit on \(\{1,2,5,7\}\)). On the radial supports \(A=\pm v\), and all their \(B\) are strictly below \(s_R=v/(rX)\), by at least \(0.2734\). On the mixed support \(A=-a,\ S=v,\ O=0\). The unique mixed profile is \(x=x_m,\ y_7=(\tau_*-r x_m^2/2)/\lambda>0\); all other slacks vanish. The two radial profiles spend the whole budget on \(x=\pm X\). Compactness and the realized witnesses imply that finite maximizers of the relaxation lie in small neighborhoods of these three points when \(h\) and \(|\tau-\tau_*|\) are sufficiently small. A fixed interval follows by shrinking the neighborhoods using the strict margins.

Here is a value-derivative argument that survives changes of optimal map. On a smooth parameter path \(\gamma(s)=(x,y)\) in one neighborhood let \(V_h(s)=\min_L H_h(\gamma(s),L)\). This is Lipschitz on compact paths because the minimization set is common, and its optimizers are interior to that set. Where \(V_h\) is differentiable choose any minimizing \(L\). For every joint direction \((d_s,d_L)\), the maximum of the active directional derivatives of \(H_h\) is at least \(V_h'(s)d_s\). Indeed \(H_h(s+\delta s,L+\delta L)\ge V_h(s+\delta s)\) with equality at the chosen point. Locally (1) is a maximum of finitely many smooth products, since both unscaled norm factors are positive. Separating a point from a finite convex hull now puts \((V_h'(s),0)\) in the convex hull of the active joint gradients. Along convergent sequences with \(h\to0\) the forward and reverse weights each sum to one in the limit. Indeed the two partial derivatives of (1) with respect to \(F_L,R_L\) are \((1+mR_L)/(1+m^2\det L)\) and \((1+mF_L)/(1+m^2\det L)\). Both converge uniformly to one on the compact ball, and the convex combination of active pairs has total mass one. The zero map-gradient gives equality of their trace-free moments, hence full matrix moments. Complementarity gives \(\pi z=N(z)\). Consequently every limiting path derivative is \(\pi z'\) for an optimal limiting dual. This argument uses joint derivatives and compactness of primal optimizers, with no derivative of the selected optimizer and no assumption that an arbitrary trial map gives a lower bound.

At a radial profile solve the smooth budget for \(x\) using \(\partial_x E_0=rx\ne0\), with its chosen sign. At constant budget, the derivative in \(y_i\) tends to \(\pi b_i-\lambda_i s_R<0\), where \(b_i=0\) for the ten other directions. The energy derivative tends to \(s_R>0\). In the mixed neighborhood solve for \(y_7>0\). The constant-budget derivative in any \(y_i,\ i\ne7\), at fixed \(x\), tends to \(\pi b_i-b\lambda_i<0\); the energy derivative tends to \(b>0\). The strict signs are uniform after shrinking the neighborhoods, by the compact limiting gradient argument. Integrate the one-dimensional Lipschitz values along the coordinate segments. At a maximizer the budget is spent exactly and every disfavored slack vanishes. This step takes place on the smooth relaxation, so a decreasing-slack segment need not itself remain an actual lift. Its terminal maximizing choices are genuine by C, \S 3. We have reduced the full supremum to the larger of the two radial scores and the score on the split family, optimized over \(x\) near \(x_m\).

\section{Computing the actual finite alignments}

Represent the trace-free entries of \(L\) by \((z_{00},z_{01},z_{10})\), so \(z_{11}=-z_{00}\). Introduce \(\ell,w\) and impose \(F_j\le\ell,\ R_j\le w-\ell\). Number the reverse rows \(10+j\). Minimizing \(w\) gives the sum of the forward and reverse affine maxima. Its difference from (1) is \(O(h^4)\) in the scaled score, uniformly and with Lipschitz constant \(O(h^4)\) in bounded \(L\). This accounts also for determinant and product terms. The following stronger selection identifies the exact finite map.

\subsection*{Radial alignment and the vanishing dual weights}
In order of increasing and decreasing radius the active rows are
\[
 (4,9,10,11,17),\qquad (0,1,7,14,19).
\] Each five-by-five block is invertible at zero. Solve it for the primal variables and solve its transpose for the dual weights. All other primal margins have strictly positive first nonzero coefficient by order one. The five positive dual weights (in the minimizing sign convention) have leading orders \(1,0,0,2,0\) and \(0,2,0,1,0\), respectively, with positive leading coefficients. Finite feasible primal/dual equality therefore holds for small positive \(h\). These signs hold on an open radius-budget interval by the polynomial checks described below. More explicitly, let \(A_*\) be the active block, \(p_*\) its solution, and \(\mu_i\) the positive weights. For a feasible epigraph vector \(p\), its vector of active residuals is \(d=A_*(p_*-p)\ge0\). Its excess linear objective is \(\mu\cdot d\ge c h^2\|d\|_1\). Since the active block has uniformly bounded inverse, any feasible vector has excess above the linear optimum at least a constant times \(h^2\) times its distance from the optimum: the excess is the dual-weighted sum of its five nonnegative active residuals. For each \(L\), choose the tightest \(\ell,w\). The Lipschitz error \(O(h^4)\) for the exact score is strictly smaller than this growth. This proves that the same map minimizes (1), uniquely after the scalar and sign choices.

\subsection*{The mixed alignment} Near its limiting profile there is one exposed dual, positive on forward rows 2 and 7 and reverse rows 11 and 16. At any exact map minimum the necessary zero-gradient convex-hull condition of \S 3 applies in the map variables alone. Every limiting choice of those weights gives the unique limiting dual; all four weights are consequently positive for small \(h\) close to the profile. Thus every optimal map ties these four exact rows. With shear coordinate \(s=z_{01}\), the four equations solve for the other four unknowns as an affine function of \(s\), with a nonsingular block. The allowable shears form a compact interval. At the limiting profile its endpoints, determined by rows 13 and 19 respectively, are \((-714-172q+473q^2+104q^3)/144\) and \((-266-64q+179q^2+42q^3)/48\). The endpoints are distinct. Every row outside the four common ties and the active endpoint row is strictly slack there. These inequalities persist in a common neighborhood.

Along this line the exact score (1) is a quotient of two quadratics in \(s\), with positive denominator. Its derivative numerator is quadratic. All terms of order below \(h^4\) vanish identically in the neighborhood. For detail, first form the homogeneous four-row equations with base normals and base endpoints on both sides. There is an exact signed dependence of the four matrix rows: express \(n_3\otimes P_1\) once in the two normals incident to \(P_1\) and once in the two endpoints of side 3. Their independence persists; the signed dependence is transverse, with positive mass on rows 2,7 and negative mass on 1,6, as at the limit. Evaluation on the identity equates its two masses. Hence the derivative of \(w\) along the homogeneous base shear is exactly zero. In the moving mixed system the four row coefficients differ from these base rows by \(O(h^4)\): \(P'_1-P_1=O(h^4)\), \(P'_4-P_4=O(h^4)\) from the split formula and the four-contact identity at zero release, and both \(n'_0-n_0\) and \(n'_3-n_3\) are \(O(h^4)\) by the two incident projection equations on each long side, with uniformly independent endpoints. This argument does not require the raw displacement of \(P_3\) to be \(O(h^4)\). The inverse four-row block is bounded. The derivative of the affine \(w\) is therefore \(O(h^4)\); the remaining terms of (1) carry \(h^4\) explicitly. Analyticity gives common divisibility. At the limiting mixed profile the coefficient of \(h^4\) in the derivative numerator is the negative constant \(-(13+2q+7q^2+12q^3)/24\); its linear and quadratic shear coefficients are exactly zero. The derivative is strictly negative throughout the interval for nearby parameters. The unique exact alignment is at row 19, hence uses the five-row basis \((2,7,11,16,19)\). 

Both scores now extend analytically to \(h=0\) after dividing by \(h^4\). On the split family solve \(E_h(x,y_7)=\tau\) analytically. The finite scaled score has limiting value \(-ax+b(\tau-rx^2/2)\) locally and second \(x\) derivative \(-br<0\). Therefore it has a unique analytic optimizing radius \(x_h(\tau)\to x_m\). This uniqueness holds in a fixed neighborhood of \(x_m\). The strict limiting separation in \S3 excludes split radii outside that neighborhood from attaining the full maximum for sufficiently small \(h\) near the switch. This rules out undetected improvements by a slightly different split radius.

\subsection*{Hand check of the delicate neutral-shear sign}

In the limiting frame write \(p=(1,1)\), \(n=(-1,1)\), \(s_0=2-r,\ \theta=r-1\). Vary the shear \(s=z_{01}\) on the four-tie line. Its limiting trace-free direction is \(p\otimes n\), which has \(01\)-entry one and makes all four moment slopes zero. Let \(z_6,z_7\) now mean the two \emph{normal signals} on side 3, and \(w=F_L+R_L\) the limiting scaled width on that line. For the mixed controls \(z_6=\theta x,\ z_7=(1+r)y_7\) and \(w=-ax+vy_7\), hence \(z_7-z_6=rw\).

Use the exact base signed dependence, whose limiting weights on rows \(1,2,6,7\) are \((-a,a,-1/r,1/r)\), to subtract the common base row slopes before dividing by \(m\). In the forward rows, the \(P_1\) change is \(o(m)\) (its only changing coordinate is \(1-h^2/(1-d)\)); for the \(P_4\) change the factor \(n p=0\) kills the leading contribution. The reverse row at \(P_1\) has \(n P_1=0\) in the limit. On the reverse row at \(P_3\), \(nP_3=1\). Since \(p=(P_3^0-P_4^0)/\theta\), the two moving normal incidence equations give \((n'_3-n_3)p/m\to(z_7-z_6)/\theta\). Thus \(w_s/m\to-(z_7-z_6)/(r\theta)\). In the nonlinear correction \((F_L R_L-\det L)_s\), both limiting norm slopes vanish, while \(-(\det L)_s={\rm tr}(L(p\otimes n))=nLp=(z_7-z_6-w)/\theta\). Combining the two terms gives
\[
 \lim_{h\downarrow0}m^{-1}\partial_s H_h
 =[(1-1/r)(z_7-z_6)-w]/\theta=-r w<0.
\]
The squared denominator used when differentiating tends to one. This proof works throughout the mixed neighborhood and agrees with the exact constant certificate at the tie. It explains why dropping the determinant correction merely on the grounds that it is usually small would not justify the finite alignment selection here.

\section{Equal-deficit jets and the switch}

In this section \(Z\) again denotes the physical scalar radius. The full alignment result reduces the remaining operations to analytic implicit equations with nonsingular derivatives. Here are reproducible details of coefficient extraction. Write \(\Gamma=2+r-a_{\rm raw}h,\ \sigma=2-r+(b_{\rm raw}+2-r-\theta\beta)h\), use the image vertices from C, \S 3, and set \(V_s=E_1+\Gamma E_2,\ J_z=(-\sigma,1+h-\sigma)\). Here \(E_1=(1+h,d)\), \(E_2=(\beta h,U_y)\), with \(U_y=1+\beta h-\beta h^2/\sigma\) and \(d=\Gamma h U_y/(1+\Gamma\beta h)\). In this frame the five polygon vertices are
\[
 E_1,\quad (1-h^2/(1-d),1+h),\quad E_2,\quad J_z,\quad -E_1+ghV_s.
\]
Write \((A_s,D_s)\) for the coordinates of the second vertex in the basis \(E_1,E_2\). With \([u,v]=\det(u,v)\), the split amplitude is
\[
 g=[1+(1+\Gamma\beta)h]^{-1}+ h c_7/(-[V_s,e_1+J_z]).
\]
For each \(t,c_7\) solve the three equations \(Z-1-C_h=0,\ k_0(1+(A_s-D_s)(Z-1))-z_y A_s Z=0,\ C-W_d=0\), where \(k_0=z_y A_s-z_xD_s\). Here \(C_h\) is the diagonal cap, \(C,W_d\) are the competing and diagonal centered costs, and \(z_x,z_y\) are the coordinates of \(J_z\) in the frame \((E_1,E_2)\). The frame coordinates \((A_s,D_s)\) are denoted \((A,D)\) in F. On these contacts the actual gap is \(W_d-F(Z,1)\). The two centered costs and the endpoint contact formulas are F, (8)--(12), in the frame of C, \S3; the exact series implementation is supplied. The split side normal is evaluated without dividing by a vanishing short length.

Divide each contact equation by \(h\) and use its leading Jacobian in \((a_{\rm raw},b_{\rm raw},\beta)\). The leading residual vanishes at the standard starred raw controls and the \(3\times3\) block is nonsingular. Recursively solve one linear system per coefficient. This is Hensel substitution in the analytic contact identities, with a residual check at every retained order. On \(c_7=0\) compute the \(h^j\) coefficients of the gap for variable \(t\), and impose stationarity. Writing \(t_*(h)=t_0+t_1h+t_2h^2+O(h^3)\), we obtain
\[
 \begin{aligned}
t_0&=(-10940-8481r)/1728, & t_1&=(1863698+1330711r)/31104,\\
t_2&=(-12610732956-8941772243r)/17915904.&&
\end{aligned}
\]
Stationarity through degree four is recorded for the higher radial comparison. Polynomial interpolation here is exact: with \(s=ht\), the divided residuals are analytic in \((h,s)\) and the raw-controls Jacobian is invertible at the base. Hence an \(h^j\) coefficient after substituting \(s=ht\) has degree at most \(j\) in \(t\). Differentiation of the resulting polynomials gives the stationarity equations. Along \(y_7=0\) the leading normalized gap is exactly quadratic with curvature \(-r\).

At \(\tau=\tau_*\) invert the actual budget separately in each sign. For the radial controls \(x_0=\pm X\) use \(x=x_0+h x_1\); the split uses \(x=x_m\) and \(y_7=y_0+h y_1,\ y_0=(\tau_*-r x_m^2/2)/\lambda\). Cancel the \(h^7\) gap residual using divisors \(rx_0\) and \(\lambda\), respectively. The higher radial jets repeat this inversion to match through \(h^9\). The leading maximizer in \(x\) on the mixed branch is stationary, so optimizing its finite radius changes the scaled score only at \(O(h^2)\). For reference, at \(\tau=\tau_*\) the optimized split radius satisfies \(x_h=x_m+h(1388-24q-31q^2-144q^3)/864+O(h^2)\). This coefficient follows by differentiating the first score coefficient at fixed budget and dividing by \(br\).

The following entries are for \(\rho/h^4\) at the common prescribed deficit \(e=\tau_*h^6\); the coefficient of \(h\) for the true score agrees with the affine proxy by (1).

\begin{center}\small\begin{tabular}{@{}lcc@{}}\toprule
Branch & Constant & Coefficient of \(h\) \\ 
Increasing radius & \(vX\) & \(-(3847+3694q+2847q^2+2000q^3)/1152\) \\ 
Decreasing radius & \(vX\) & same \\ 
Optimized split release & \(vX\) & \((28083+18488q+20527q^2+21308q^3)/3456\)\\ \bottomrule\end{tabular}\end{center}

The higher radial difference of the two proxies is the same as for the true metric through scaled order three, by the absolute \(O(h^8)\) metric error. For \(U=\sqrt{2\tau/r}\) the coefficients of orders zero, one and two in the decreasing-minus-increasing difference vanish and the order-three coefficient is \((4+3r)U^2/2\). To verify the identities on a common interval, factor the radial budget using exact stationarity:
\(E_h(x,0)=x^2\phi(h,hx)\), where
\(\phi(h,u)=-\int_0^1(1-s)f_{tt}(h,t_*+su,0)\,ds\) is analytic and \(\phi(0,0)=r/2\).
In the signed coordinate \(U=\pm\sqrt{2\tau/r}\), set \(u=h x\). The relation \(hU=u\sqrt{2\phi(h,u)/r}\) has an analytic inverse at zero. It vanishes when \(hU=0\), hence \(x=U\Psi(h,hU)\). Every unscaled analytic incidence expression on that branch has an order-\(k\) coefficient polynomial of degree at most \(k\) in signed \(U\). Dividing a signal by \(h^4\) gives degree at most \(j+4\) at order \(j\). The affine system inherits that bound by the constant invertible leading block and coefficient recursion. Eight exact arguments determine the polynomials through order three. A separate evaluation at \(U=X\) checks the interpolants there. Only the five basic primal rows are exact equalities. For each of the fifteen nonbasic residuals, the first nonzero coefficient polynomial occurs at order zero or one in \(h\) and evaluates positively at \(X\). Each dual weight likewise has a positive leading coefficient at \(X\), at the order listed in \S4 (at most two). The interval checker requires all these signs. The strict signs therefore persist uniformly on an open interval of budgets about the tie.

The decreasing-radius sign therefore wins at every sufficiently small positive \(h\) in the chosen interval. The mixed score minus the decreasing radial score has \(\tau\) derivative \(b-v/(rX)=1.5157253204\ldots>0\) at the limiting switch. By the implicit function theorem the zero persists uniquely and analytically. Comparing the \(h\) column in the table gives \(\kappa=(R_1-S_1)/(b-v/(rX))\). This proves the stated sign, value, side of the switch and uniform \(O(h^8)\) deficit remainder locally. The analytic continuation of the problem to \(h=0\) selects finite-\(h\) maps; it does not assert uniqueness in the limiting trace-free alignment problem itself.

\section{Finite evaluation of the switch}
There is also a direct projective formula for all three finite alignments. For a branch's five listed rows, impose equality within the forward group for \(n_i A P'_l\) and within the reverse group for \(n'_i{\rm adj}(A)P_l\). These give three homogeneous linear equations in four entries of \(A\). The four alternating \(3\times3\) cofactors give its projective coordinates. The rank is three by the nonsingularity of the trace-normalized five-row blocks above. Take the sign at the identity. Multiply one active forward and one active reverse evaluation and divide by \(\det A\) for the exact sandwich factor. The active-map optimality proof is what authorizes this evaluation. The script \path{projective_jets.py} implements this computation separately from the affine minimization and reproduces both seventh-order results in the exact number field.

For a finite implicit equation for the switch, solve the actual budget on the decreasing radial family and on the split family at variable \(x\). Equate their projective sandwich factors and impose the fixed-budget \(x\) stationarity equation for the split factor. The limiting switch derivative and the mixed radius curvature are nonzero. These two equations select the crossing and the optimized radius together. The two attaining classes at the tie are distinct: the optimal hexagon sandwich on the radial body has the seventh contact and its antipode; on the split body those contacts are strict. C, \S 3, gives uniqueness of the hexagon map up to its symmetries, and the other strict geometry tests persist.

The following table gives the numerically computed switch and its scaled correction. Each numerical solution enforces the branch budget on both families. Newton iteration starts from the predicted first-order switch and radius corrections. The solver checks residuals, all finite side tests and full norm products at the specified bases. The radial optimum is justified by the analytic growth argument; this seeded computation does not search competing radial maps. No effective all-decagon cutoff at the listed distances is being certified.

\begin{center}\small\begin{tabular}{@{}lcc@{}}\toprule
\(h\) & Computed \(\tau_c\) & \((\tau_c-\tau_*)/h\) \\ 
\(2^{-10}\) & 0.40615593250146326 & \ensuremath{-}29.81306512 \\ 
\(2^{-14}\) & 0.43338897647636833 & \ensuremath{-}30.82284951 \\ 
\(2^{-18}\) & 0.43515242638492031 & \ensuremath{-}30.88777930 \\ 
\(2^{-22}\) & 0.43526288872242065 & \ensuremath{-}30.89184470\\ \bottomrule\end{tabular}\end{center}

A separate numerical search of the split radius found another local maximum, at positive \(x\), associated with the limiting circuit \(\{1,2,5,7\}\). At the computed crossing the principal split maximum exceeded it in \(\rho/h^4\) by about \(0.004916\) at \(h=2^{-14}\) and \(0.000251\) at \(h=2^{-7}\). The root table compares the decreasing radial branch with the principal split branch; its solver does not search this secondary maximum. The strict limiting circuit gap in \S3 supplies the asymptotic exclusion.

At \(2^{-22}\) the fitted shift in the optimizing mixed \(x\), divided by \(h\), was 1.24240818, against the exact first coefficient 1.24240769. Nine finite projective solves also reproduced the displacement after exchanging the bodies and after independent nonsingular frame changes. Seventy constant-budget perturbations in the full relaxed slack chart lowered displacement in all the disfavored tested directions. Their role is to challenge the saturation proof; general relaxed points have not been identified with actual optimal lifts.

For a separate finite test, round nine numerical polygon pairs to dyadic coordinates. For each pair an exact rational cap-matching argument and minimization on the edges of a polytope exclude all better real linear maps, including orientation-reversing maps. At \(h=2^{-14}\) the rounded split pair loses at the lower sampled budget and wins at the higher one. The exact inputs, certificates and proof of the edge reduction are in the support. Rounding leaves the deficits of the rational bodies uncertified.

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The local interval in \(e/h^6\) includes moving deficits. An effective upper endpoint for \(h\), further switches at larger deficits and the regime \(e\asymp h^4\) remain open. At \(h=2^{-7}\) the secondary split maximum in Section~6 nearly ties the principal one. Locating a later change of maximizing shape would require comparisons beyond the asymptotic neighborhood.

\paragraph{Research standard, status and verification.}
The author's \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), version~2.6, editorial edition~2 \cite{aimr}, and its readability companion \cite{guide} govern this work. Theorem~\ref{th:switch} is a provisional analytic candidate. The uniform comparison requires the predecessor hypotheses and the finite saturation argument.

\paragraph{AI assistance and actual human assessment.}
The author directed the work and takes responsibility for the paper. Codex developed the proof and code and drafted the manuscript. Claude and ChatGPT reviewed earlier versions.

\paragraph{Tools and supporting material.}
The supporting ZIP contains the sources, exact and numerical checks, and the Verification and Reproducibility Report at \path{report/verification.pdf}.

\paragraph{Reuse and corrections.}
Original material is offered under CC0~1.0. Included third-party material retains its own terms. Corrections may be sent via \url{https://tally.so/r/XxVr7O}.

\Needspace{17\baselineskip}


\begin{thebibliography}{9}
\small\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}
\bibitem{cross} R.~Barritz, \emph{A stability crossover for the centering gap of symmetric decagons}, Version~1, 21 November 2026. \href{https://doi.org/10.5281/zenodo.24428251}{doi:10.5281/zenodo.24428251}.
\bibitem{stability} R.~Barritz, \emph{Sharp shape stability for the symmetric decagon centering gap}, Version~1, 20 November 2026. \href{https://doi.org/10.5281/zenodo.24405997}{doi:10.5281/zenodo.24405997}.
\bibitem{finite}
R.~Barritz, \emph{Exact finite-distance extremizers for the symmetric decagon centering gap},
Version~1, 19 November 2026.
\href{https://doi.org/10.5281/zenodo.24381166}{doi:10.5281/zenodo.24381166}.
\bibitem{quartic}
R.~Barritz, \emph{The sharp quartic centering gap and extremal profiles of
symmetric decagons}, Version~1, 18 November 2026.
\href{https://doi.org/10.5281/zenodo.24354358}{doi:10.5281/zenodo.24354358}.
\bibitem{bl}
K.~Bezdek and A.~E.~Litvak, On the vertex index of convex bodies,
\emph{Adv. Math.} \textbf{215} (2007), 626--641.
\href{https://doi.org/10.1016/j.aim.2007.04.016}{doi:10.1016/j.aim.2007.04.016}.
Pinpoints refer to \href{https://arxiv.org/pdf/1110.4334v1}{arXiv:1110.4334v1},
19 October 2011.
\bibitem{aimr}
R.~Barritz, \emph{AI Assisted Mathematical Research Public Release Standard},
version~2.6, editorial edition~2, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.
\bibitem{guide}
R.~Barritz, \emph{Organization and readability of mathematical papers
prepared with AI}, Version~1, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844043}{doi:10.5281/zenodo.23844043}.
\bibitem{ce} R.~Barritz, \emph{Cubic extremizers of the symmetric decagon centering gap}, Version~1, 17 November 2026.
\href{https://doi.org/10.5281/zenodo.24324297}{doi:10.5281/zenodo.24324297}.
\end{thebibliography}
\end{document}